\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\usepackage[expansion=false]{microtype}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={The Ottaviani–Paoletti conjecture for Veronese embeddings of degrees 6 to 13}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Sch}{\mathbb S}
\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathbb H}
\newcommand{\ext}{\bigwedge}
\newcommand{\prim}{\mathrm{prim}}
\newcommand{\alt}{\mathrm{alt}}

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\title{The Ottaviani--Paoletti conjecture for Veronese embeddings of degrees 6 to 13}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 28, 2026}
\begin{document}
\maketitle
\begin{abstract}
In 2001 Ottaviani and Paoletti conjectured that the $d$-th Veronese embedding of $\mathbf P^n$ satisfies property $N_{3d-3}$ for $d\ge3$.
For $p\ge1$, $N_p$ means that quadrics generate the ideal and the resolution stays linear through step $p$.
We prove the conjecture over the complex numbers in every dimension for $6\le d\le13$, with the best possible bound for $n\ge2$.
For $d\ge14$ we prove $N_{\lfloor(5d+7)/2\rfloor}$, which falls short of the conjectured bound.
The plane case is classical by work of Green and Birkenhake. Vu treated degrees three and four and Joha's preprint gives degree five.
Using Joha's reduction, we restrict relations to planes and show how to lift the solutions back to projective space.

This work has not yet been reviewed by experts. The proofs, text, Lean formalization of the integer estimates, literature searches and reviews were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip


\section{Introduction}

How long does the minimal resolution of a Veronese ring stay linear?
Let $V$ be a complex vector space of dimension $n+1$, with $\PP(V)=\PP^n$ parametrizing line quotients.
Put $S=\Sym V$ and $S_e=S^eV$. Write $H_i(e)$ for the middle homology of the Koszul complex
\[
 \ext^{i+1} S_d\otimes S_{e-d}\longrightarrow
 \ext^i S_d\otimes S_e\longrightarrow
 \ext^{i-1}S_d\otimes S_{e+d},
\]
where negative indices give zero.
Projective normality ($N_0$) holds since multiplication $S^q(S_d)\to S_{qd}$ is onto.
The degree-$d$ Veronese embedding satisfies $N_p$ if $H_i(qd)=0$ for $1\le i\le p$ and $q\ge2$.
In fact these groups compute $\operatorname{Tor}_i$ of the Veronese ring $\bigoplus_{q\ge0}S_{qd}$ over $\Sym S_d$ in degree $i+q$ by the Koszul resolution of $\C$. Their vanishing gives precisely linearity through step $p$ in the terminology of Green and Lazarsfeld \cite[Introduction and Definition 1.3]{OP}.
The index is the supremum of such~$p$.

\begin{theorem}\label{thm:main}
Over $\C$, the degree-$d$ Veronese embedding of $\PP^n$ satisfies $N_p$ for every $n$, every $d\ge6$ and all $0\le p\le b(d)$, where
\[
 b(d)=2d+1+\min\{d-4,\lfloor(d+5)/2\rfloor\}
 =\min\{3d-3,\lfloor(5d+7)/2\rfloor\}.
\]
Thus $b(d)=3d-3$ through degree thirteen and $b(d)=\lfloor(5d+7)/2\rfloor$ for $d\ge14$.
For $n\ge2$ and $6\le d\le13$ the index is exactly $3d-3$.
\end{theorem}

In short, Theorem~\ref{thm:main} (proof in Section~\ref{completion}) gives
\[
 N_{3d-3}\quad\text{for }6\le d\le13,\qquad
 N_{\lfloor(5d+7)/2\rfloor}\quad\text{for }d\ge14.
\]
The first bound is sharp for $n\ge2$ because Ottaviani and Paoletti \cite[Theorem 2.1]{OP} proved failure of $N_{3d-2}$ for $d\ge3$.
At $d=14$ we obtain $N_{38}$, one short of $N_{39}$.

\paragraph{Previous bounds.}
For $n=2$ the index is $3d-3$ for $d\ge3$ \cite[Theorem 3.1 and Proposition 3.2]{OP}.
Ottaviani and Paoletti credit Green and Birkenhake \cite[Corollary 3.2]{Bir} for sufficiency.
As Ciliberto observed, a smooth hyperplane section is a plane curve of genus $g=(d-1)(d-2)/2$ embedded in degree $d^2$, so Green's bound gives $d^2-2g-1=3d-3$ \cite[Theorems 3.b.7 and 4.a.1]{GreenI}.

In every dimension Green \cite[Theorem 2.2]{GreenII} proved $N_d$, which Euisung Park \cite[Theorem 1.5]{EP} placed in a regularity theorem.
Bruns, Conca and R\"omer proved $N_{d+1}$ and gave a characteristic-free plane proof \cite[Corollary 4.2 and Theorem 4.7]{BCR}. They related $N_{2d}$ to products of Koszul cycles \cite[Corollary 5.3 and Remark 5.4]{cycles}.
Jinhyung Park \cite[\S4]{JP} remarks that a modification of the argument gives $N_{d+2}$ for $\PP^3$.
Joha's preprint \cite[Theorems 1 and 2]{Joha} gives $N_{d+5}$ for $d\ge5$. For $n\ge3$, Theorem~\ref{thm:main} improves this from $N_{11}$ to $N_{15}$ for sextics and from $N_{12}$ to $N_{18}$ for septics.

For cubics Rubei \cite{Rubei} proved $N_4$ and Vu \cite[Theorem 3.6]{Vu} proved $N_6$.
Vu's quartic preprint \cite[Theorem 4.10]{Vu4} proves $N_9$ and announces $N_{2d-2}$ in general as work in preparation. Joha gives $N_{12}$ for quintics.

\paragraph{Plan of proof.}
Restriction to lines gives the vanishing through step $2d$ (Section~\ref{obstructions} and Appendix~\ref{lines}). Write the remaining step as $p=2d+1+c$.
Joha's reduction by the number of rows of a partition lets us assume $\dim V\le c+3$.
The plane theorem handles $\dim V\le3$ as long as $p\le3d-3$, or $c\le d-4$.
In higher dimensions the resolution in Section~\ref{obstructions} leaves two possible obstructions, in $H^2(C_1)$ and $H^1(C_0)$. We need to express cycles in the first group as boundaries and account for the second group by two successive differentials.

On restricting to a plane, directions normal to it impose extra exterior multiplication relations. Section~\ref{plane} solves these relations simultaneously by interpolation.
The difficulty is to choose preimages that vary algebraically with the plane and still satisfy the cycle equation in the ambient space.
Section~\ref{lift} lifts the preimages as sections over the Grassmannian, and Section~\ref{completion} corrects their differentials one component at a time.
At the largest value of $c$, Appendix~\ref{lastproof} uses the cycle equation to improve a weight estimate from $d+2$ to $d+4$.
This lets us lift for $2c\le d+5$. Together with $c\le d-4$ this gives the minimum in Theorem~\ref{thm:main} (Lemma~\ref{num:endpoint}). At $d=14$ the plane permits $c=10$ but the lifting estimate permits only $c\le9$.

\section{The two obstructions}\label{obstructions}

Let $M_e=\ker(S_e\otimes\OO\to\OO(e))$, $Q=M_1$, $B=S_{d-1}$ and $D=S_{d-2}$.
For $t\ge0$,
\begin{equation}\label{kos}
 H_{r-1}(d+t)=H^1((\ext^r M_d)(t)).
\end{equation}
The exterior evaluation sequence has middle term $\ext^r S_d\otimes\OO(t)$ and right term $(\ext^{r-1}M_d)(t+d)$. Their sections give the chains mapping onto the boundaries and the cycles, respectively. All twists below are outside exterior powers.

The degree-$d$ Koszul resolution for the quotient $V/Q$ gives a resolution of $M_d$ with terms
$E_j=S_{d-1-j}\otimes\ext^{j+1}Q$ for $0\le j<d$.
Take the sign summand of its $r$th tensor power with graded permutations. By local splitting this resolves $\ext^r M_d$. Write $C_i$ for the term in degree $-i$, suppressing the common twist $t$.
In particular
\[
 C_0=\ext^r(B\otimes Q),\qquad
 C_1=\ext^{r-1}(B\otimes Q)\otimes D\otimes\ext^2 Q .
\]
The arrow inserts $(b x)\otimes y-(b y)\otimes x$ for $b\in D$ and $x,y\in Q$.

We use the hypercohomology spectral sequence
\[
 \mathsf E_1^{-i,a}=H^a(\PP(V),C_i(t))
 \ \Longrightarrow\ H^{a-i}(\PP(V),(\ext^r M_d)(t)),
 \qquad d_j\colon(-i,a)\longmapsto(-i+j,a-j+1).
\]
Total degree one gives \eqref{kos}. Position $i$ means homological degree $i$ and the $H^a$ row has fixed cohomological degree $a$. A slot is one tensor factor of the resolution, and a letter is a vector in one of its tensor or exterior powers.

Write $\Sch_\beta$ for a Schur functor, $T_\beta=\Sch_{\beta'}$ for the transposed shape.
For a quotient and its kernel we apply Borel--Weil--Bott \cite[Chapter 4]{Weyman} to the concatenated weights, padded to the two ranks. Subtract positions, discard ties, sort decreasingly and add positions back. The inversion count gives the cohomological degree.
The \emph{combined} shape $\beta=(l,m,\nu)$ on all $Q$ factors in $C_i$ has size $r+i$. Its tail has size $h=|\nu|$. The \emph{exterior} shape refers just to the $E_0$ factors.
Put $u=t+1$. Nonzero $H^{i+1}(C_i)$ requires
$r+i\ge(i+1)(u+i+1)$.

To say a component is covered means that it lies in the image of $d_1$ after taking the indicated quotient.

\begin{lemma}[Line reduction]\label{line}
Suppose $d\ge6$, $t\ge d-1$, and either $r\le2u-1$ or $t=d$, $r=2u+c$, $0\le c\le d-4$.
Every $H^1(C_0)$ component with $m\le u-2$ is covered by $H^1(C_1)$ modulo components with larger $h$ or with equal $h$ and smaller $l$.
\end{lemma}

See Appendix~\ref{lines} for the proof. For $r\le2u-1$ all targets have $l\ge u+1$, hence $m\le u-2$ and $r\le3u-5$ by Lemma~\ref{num:shortRange}. By downward induction on $h$ and upward induction on $l$, every $(h,l)$-component lies in $d_1H^1(C_1)$.
All higher diagonal terms vanish by size, so \eqref{kos} vanishes for $p=r-1\le2t$.
This handles $q\ge3$ for the required positions and leaves $q=2$, $p=2d+1+c$, $0\le c\le d-4$.

\paragraph{Joha's reduction by length.}
Suppose $H_p(e)$ contains an irreducible constituent indexed by a partition with $k$ nonzero rows. It survives in $k$ variables by Schur--Weyl duality applied to the complex.
By Joha's Proposition~4 \cite{Joha}, for some $i\ge0$ one has in those variables
\begin{align}
 H_{p-k-2i+1}(e+di-1)\ne0\quad\text{or}\quad H_{p-k-2i}(e+di)\ne0 .\tag{J}\label{joha}
\end{align}
We reprove \eqref{joha} at the end of Appendix~\ref{lines}.

For $e=2d$ and $k\ge c+4$ the reduced indices are at most $2d-2$ and residual degrees at least $2d-1$ by Lemma~\ref{num:lengthReduction}, impossible by the line reduction. Lengths at most three are excluded by the plane theorem since $c\le d-4$.
Thus we may assume
\[
 1\le c\le d-4,\quad 2c\le d+5,\quad 4\le\dim V\le c+3,\quad
 t=d,\quad u=d+1,\quad r=2u+c .
\]

Write $d_1$ for the maps on cohomology. By Lemma~\ref{num:diagonal} the only remaining diagonal terms are $H^2(C_1)$ and $H^1(C_0)$. It suffices to prove
\begin{align}
 \ker[H^2(C_1)\to H^2(C_0)]&=d_1 H^2(C_2),\label{first}\\
 \ker[H^2(C_2)\to H^2(C_1)]&\xrightarrow{d_2}
 H^1(C_0)/d_1H^1(C_1)\quad\text{surjectively}.\label{second}
\end{align}
For $d_2$ we first pass to page two.
Each arrow removes one combined box. Write $d_1=\partial+\delta$ according as $h$ drops or stays fixed. They anticommute and square to zero.
By Bott and Lemma~\ref{num:tailCutoff}, in $H^2(C_i)$ for $i\le2$ we have $m\ge u+2$, $h\le c+i-4$.
In $H^1(C_0)$ we have $l\ge u+1$ and $m\le u$. For $h>c$ this gives $m\le u-2$ by Lemma~\ref{num:shortRange}, covered by~Lemma~\ref{line}.
For $0\le h\le c$ put
\[
 b_h=\begin{cases}d&2h\le d+3,\\ d-1&2h>d+3.\end{cases}
\]
For planes we \emph{retain} the components with $m\ge b_h$. By Lemma~\ref{num:filtration} the second cutoff occurs only at $h=c$, called the exceptional tail. There $s=r-h=2d+2$ and $H^2(C_i)$ has no such tail for $i\le2$.

\section{Exterior multiplication on a plane}\label{plane}

On a three-dimensional quotient $U$ write $A=S^{d-1}U$, $D_U=S^{d-2}U$,
$Y=M_1$, $M=M_d$, $F_k=\ext^k M$ on $\PP(U)$.
Put $X=A\otimes Y$ and $Z=D_U\otimes\det Y$. Thus $Z\to X$ presents $M$.
On fibres $Y$ denotes an abstract two-space.

A \emph{mark} is an extra coefficient $b\in A$ on which we impose the condition that wedging $b\otimes y$ into the exterior product gives zero for every $y\in Y$. More precisely, let $P^j_n$ be the simultaneous kernel in
$\ext^n X\otimes A^{\otimes j}$ of these $j$ maps to $\ext^{n+1}X\otimes A^{\otimes(j-1)}\otimes Y^*$.
For $0\le j\le h\le c$, $s=r-h$, let $T(j,s;b_0)$ have terms
\[
 S^i Z\otimes P^j_{s-i},
\]
retaining second row at least $b_0$ on the exterior $Y$ shape before the determinants from $Z$. The differential inserts a relation from $Z$ on the left. It preserves the cutoff since the exterior shape gains a box.

Plane solutions must respect permutations of the marks. For auxiliary labels in $R$, the alternating summand means the sign component under simultaneous permutation of marks and factors of $R^{\otimes j}$. Write $D_i^a=H^a(T_i(d))$. In the alternating version, tensor these groups with $R^{\otimes j}$ and take the sign component. In both versions we need surjections
\[
 D_2^2\xrightarrow{d_1}\ker(D_1^2\to D_0^2),\qquad
 \ker(D_2^2\to D_1^2)\xrightarrow{d_2}\coker(D_1^1\to D_0^1).
\]

\begin{lemma}\label{marked}
For $j\le b_0\le d$ we have $\HH^1(T(j,s;b_0)(d))=0$.
In particular \eqref{first} and \eqref{second} hold with $T$ in place of $C$, also on alternating summands with auxiliary label factors.
\end{lemma}

\begin{proof}
We show in Appendix~\ref{paths} that deleting each layer with fixed second row $b$, $j\le b<d$, removes a complex exact through homological degree two. Its hypercohomology in degrees zero and one vanishes by dimension. Take $b_0=j$.
Write $C(k)_i=S^i Z\otimes\ext^{k-i}X$ for the resolution of $F_k$. For $j=0$ use the plane theorem with $s\le3d-2$ (Lemma~\ref{num:markedParams}).

For $j>0$ put $k=s-2j$. Then $1\le k$ and $k+3j=s+j\le r\le3d-2$ by Lemma~\ref{num:markedParams}.
There is a presentation by complexes
\begin{equation}\label{pres}
 \bigoplus_{\ell=1}^j R_\ell\longrightarrow
 (S^3 A)^{\otimes j}\otimes(\det Y)^j\otimes C(k)
 \longrightarrow T(j,s;j)\longrightarrow0 ,
\end{equation}
exact at the middle for second rows at least $j+1$ and onto at the right throughout. Here
$R_\ell=S^4 A\otimes(S^3 A)^{\otimes(j-1)}\otimes(\det Y)^j\otimes Y\otimes C(k-1)$.
For each cube $b^3$ insert $b\otimes y_1,b\otimes y_2$ and mark $b$, using $y_1\wedge y_2$ from its determinant. In $R_\ell$ send $b^4$ to $b^3$ in slot $\ell$ and wedge $b\otimes y$ on the right. Repeated letters give zero in the composite. Appendix~\ref{paths} proves the exactness assertions.

Twist by $d$, so the determinants change the twist to $a=d-j$ up to a constant line. Appendix~\ref{points} proves for general $b_1,\dots,b_j$ that
\begin{equation}\label{wedge}
 H^1(Y\otimes F_{k-1}(a))^{\oplus j}
 \longrightarrow H^1(F_k(a))
\end{equation}
is onto. On the $\ell$th summand the map is induced by
$\phi_\ell(y\otimes\xi)=\xi\wedge(b_\ell y)$. We also prove $H^2(Y\otimes F_{k-1}(a))=0$.
Let $R$ be the kernel of the surjection in \eqref{pres}. The possible missing part of $R_0$ at second row $j$ has zero $H^2$ by Bott. Since $\HH^2$ on a plane is the cokernel on $H^2$ from term one to zero, right exactness of $H^2$ gives a surjection from $\bigoplus_\ell\HH^2(R_\ell(d))=0$ onto $\HH^2(R(d))$.
Thus the middle term surjects on $\HH^1$ onto the target. Its $\HH^1$ is already spanned by the relations by \eqref{wedge}, using $b_\ell^4$ in slot $\ell$, since general tuples of cubes span.
The last assertions follow from the two-dimensional cohomology spectral sequence and equivariance.
\end{proof}

\section{Lifting plane relations}\label{lift}

Let $G$ parametrize three-dimensional quotients $U$ of $V$ with kernel $K$. Put
\[
 P=\ker(B\to A),\qquad I_d=\ker(S_d\to S^d U),\qquad P'=(K)^2_d,
\]
where $(K)$ is the ideal generated by $K$ in $S$. Thus $I_d/P'=A\otimes K$.
On a plane $Q$ is an extension of $Y$ by $K$.
The piece of least $K$ degree in $\Sch_{l,m,\nu}Q$ is $\Sch_{l,m}Y\otimes\Sch_\nu K$.
In a splitting it is the joint kernel of the derivations replacing $K$ by $Y$ under all maps $K\to Y$. Call this kernel the \emph{primitive part}. A highest vector for the two blocks is highest for the whole group precisely when these additional raising operators kill it.

Restriction followed by least-degree projection identifies the cohomology in question with sections over $G$ of the coefficient factors times
\begin{equation}\label{weights}
 W\otimes\Sch_\nu K,\qquad
 W=\begin{cases}
 \Sch_{l-1,u,m}U & (H^1,\ m\ge d-1),\\
 \Sch_{l-1,m-1,u+1}U & (H^2).
 \end{cases}
\end{equation}
Here $i\le2$ and in the first case we use tails at most $c+1$.
To verify this, let $I$ be a hyperplane in the current projective space and $\mathcal B=\Sch_\beta Q$ there. Restrict one hyperplane at a time using
\[
 0\to\mathcal B(d-1)\to\mathcal B(d)\to
           \mathcal B(d)|_I\to0.
\]
At twist $d-1$ the shifted line weight is $d-2$. For the next cohomology after $H^1$, the second part would have to satisfy $m-3>d-2$, impossible since $m\le u=d+1$.
After $H^2$ the third part would have to satisfy $\nu_1-4>d-2$, whereas $\nu_1\le c+1<u+2$. Interlacing preserves both upper bounds, so restriction on cohomology is onto at every step.
A splitting on the plane then projects onto the indicated factor. Bott on $G$ gives the same irreducible representation as on $\PP(V)$, so the resulting nonzero equivariant map is an isomorphism.

Call a summand \emph{horizontal} if both tails, exterior and combined, have size $h$ and the exterior second row is at least $b_h$. These form a subcomplex at fixed $h$ since the exterior rows can only grow and the combined tail can only shrink. The slots other than $E_0$ must be $E_1$ slots, each contributing two boxes to the first two rows. Since the exterior factors already require all $h$ letters from $K$, the part of least $K$ degree is
\[
 S^iD\otimes(\det Y)^i\otimes
 \left[\ext^{s-i}(B\otimes Y)\otimes\ext^h(B\otimes K)\right]_{\prim}.
\]
Project the unmarked coefficients $B,D$ to $A,D_U$. This gives the first of two complexes $L'_h,L_h$ with terms
\begin{equation}\label{planes}
 S^iZ\otimes\left[\ext^{s-i}X\otimes\ext^h J\right]_{\prim},
 \qquad J=B\otimes K,\ I_d,\quad\text{respectively},
\end{equation}
with the same exterior cutoff. Replacements on $J$ use $J\to A\otimes K$.
Multiplication on the marks gives $L'_h\to L_h$.
These are maps of complexes upon restriction. A higher $K$ degree could contribute only by multiplication of a $K$ letter from a pair. The other letter must lie in $Y$, so its coefficient lies in $P$ and projects to zero.

Filter \eqref{planes} by at least $j$ marks from $J_0=\ker(J\to A\otimes K)$.
By local splitting the pieces are
\begin{equation}\label{gr}
 \ext^j J_0\otimes(T(h-j,s;b_h)\otimes K^{\otimes(h-j)})_{\alt}.
\end{equation}
Alternation is simultaneous on the remaining labels and their $K$ factors.
Indeed after alternation it suffices to contract the last mark against every covector on $K$ and wedge its coefficient against both $Y$ letters. Moving any other mark there gives the other kernel tests.

\paragraph{Lifting sections.}
For $0\le h\le c$ write $A^a_{i,h}$ for the horizontal summand of $H^a(C_i)$ at tail size $h$.
For $L=L'_h,L_h$ let $D^a_i(L)$ be the bundle on $G$ with fibre $H^a(\PP(U),L_i(d))$. Write $\Gamma$ for sections over $G$ and $\mathcal F^j$ for the filtration by marks above, which splits locally on $G$.
Take $a=1,2$ and $0\le i\le2$.
\begin{itemize}
\item[(a)] The projection $\pi_L\colon A^a_{i,h}\to\Gamma D^a_i(L)$ is onto for both complexes when $2h\le d+3$, and for $L'_c$ at the exceptional tail.
\item[(b)] For $2h\le d+3$ and $0\le j\le h$ the induced map
\[
 \pi_L^{-1}(\Gamma\mathcal F^j D^a_i(L))
 \longrightarrow \Gamma\operatorname{gr}^j D^a_i(L)
\]
is onto.
\item[(c)] The kernel of $\pi_{L'_h}$ on $A^1_{0,h}$ lies in $d_1 H^1(C_1)$ modulo tails larger than $h$.
\end{itemize}

\begin{lemma}\label{sections}
Horizontal sections lift sections of the full terms of \eqref{planes} in both cohomology rows through position two. At the exceptional tail we require this only for $L'_c$.
For $2h\le d+3$ they also lift arbitrary sections of each piece \eqref{gr} in terms zero through two, with projection in the prescribed filtration step.
In retained $H^1(C_0)$ the kernel of projection to $L'_h$ is covered by $d_1$ modulo larger tails.
\end{lemma}

\paragraph{Detecting boundaries.}
Replace $Q$ by $Y\oplus K$ in the sign construction, with $Y$ an abstract two-space. In each slot keep only the differential multiplying a $K$ letter into the coefficient. It vanishes in degree zero. The terms are
\[
 S_{d-f-\epsilon}\otimes\ext^f Y\otimes\ext^\epsilon K,\qquad
 f+\epsilon\ge1,\qquad\text{degree } f+\epsilon-1 .
\]
This differential commutes with all replacements $K\to Y$, since contraction uses a covector zero on $Y$. For $f=0,1,2$ the homology is respectively $I_d,X,Z$ in degrees $0,0,1$. Lifting to $B\otimes K$ shows that replacements act only from $I_d$ to $X$, via $I_d\to A\otimes K$.

For $0\le h\le c-3$ let $B_{i,h}^2$ be the entire tail-$h$ part of $H^2(C_i)$, with negative tails zero. Pass to slot homology before taking the primitive part. Equivariance sends primitive cycles to primitive classes, giving
\[
 \kappa_h\colon\ker(\partial\colon B_{1,h}^2\to B_{0,h-1}^2)
      \longrightarrow \Gamma D_1^2(L_h).
\]
We need $\ker\kappa_h=\partial B_{2,h+1}^2$.

\begin{lemma}\label{normal}
In $H^2(C_1)$ a $\partial$-cycle maps naturally to plane $H^2$ sections of term one of $L_h$, by taking its class for the differential removing $K$ letters before imposing primitivity. A cycle with zero class is a $\partial$-boundary on sections. On horizontal terms this class map is the projection above.
\end{lemma}

At $h=c$ with $2c>d+3$ we replace the separate lifts in (b) by surjectivity of
\[
 \Gamma D^1_1(L'_c)\xrightarrow{d_1}\Gamma D^1_0(L'_c).
\]

\begin{lemma}\label{last}
At the exceptional tail, the map of plane $H^1$ from term one to term zero of $L'_c(d)$ is surjective on sections over $G$.
\end{lemma}

Appendices~\ref{secproof}--\ref{lastproof} prove these lemmas. In Lemma~\ref{normal} the exterior cutoff costs nothing on horizontal terms since $m-i\ge u$.
For $2h\le d+3$, consider a cycle in $\Gamma D^2_1(L)$. In its first nonzero filtration quotient \eqref{gr}, Lemma~\ref{marked} gives a term-two preimage. We can split the map onto cycles equivariantly for $U$ and the labels by reductivity, tensoring the splitting with the unchanged exterior power of $J_0$. Thus the preimage varies algebraically over $G$. Lift it horizontally by Lemma~\ref{sections}(b) and subtract its differential. The cycle now belongs to the next filtration step. Iteration gives a horizontal preimage on projection, starting in the same filtration step as the cycle.

\section{Proof of Theorem 1}\label{completion}

By Section~\ref{obstructions} it remains to prove \eqref{first} and \eqref{second}. They kill the two terms of total degree one, first at $H^2(C_1)$ and then at $H^1(C_0)$, so \eqref{kos} vanishes.

\paragraph{Step 1. Exactness at $H^2(C_1)$.}
For \eqref{first} take a $d_1$-cycle and let $x$ be its component at the smallest tail $h$. Then $\partial x=0$. Match its class in $L_h$ by a horizontal section $x_{\mathrm{hor}}$, lifting successive pieces by Lemma~\ref{sections}. We have $\partial x_{\mathrm{hor}}=0$, because in $C_0$ the combined shape equals the exterior shape and adding one box to a horizontal $C_1$ summand at tail $h$ cannot drop the tail size to $h-1$. Hence $x-x_{\mathrm{hor}}$ is a $\partial$-cycle with zero class in $L_h$, so by Lemma~\ref{normal} the difference is $\partial y$ from tail $h+1$. Subtract $d_1y$ so that $x$ is horizontal.
Its projection is now a plane cycle since $\delta x$ is canceled by a $\partial$-boundary. Lift a plane preimage as above and subtract its differential. The remainder at $h$ has zero class, so Lemma~\ref{normal} again removes it using tail $h+1$. Increasing $h$ proves \eqref{first}.

\paragraph{Step 2. Comparing second differentials.}
A horizontal term-two source whose projection to $L'_h$ is a plane $H^2$ cycle can be completed to a global $d_1$-cycle by adding larger tails.
Its differential projects to zero in $L_h$ by the map $L'_h\to L_h$. Cancel this differential at $h$ using Lemma~\ref{normal}, then fill the remaining cycle by the preceding paragraph.

The second differential of this completion has no smaller tails. At $h$ it projects to the plane second differential modulo plane $d_1$ images.
To see this, choose vertical \v Cech cocycles by combined shape, apply the arrow, take vertical primitives separately by shape and apply the arrow again. A path from $H^2$ to $H^1$ must lower $m$ twice,
\[
                 u+2\longrightarrow u+1\longrightarrow u .
\]
Thus both removals are in row two and the tail stays fixed. The middle shape is acyclic by Bott, so the primitive is unique modulo boundaries. At $h$ take primitives respecting also the exterior splitting. This path stays horizontal, and restriction and projection commute with both arrows. The plane has the same unique possible path. This proves the comparison even though the leading source alone need not be a global cycle.

\paragraph{Step 3. Surjectivity onto the cokernel in \eqref{second}.}
We descend in $h$. At each tail we work modulo larger tails and $d_1 H^1(C_1)$, and show that every remaining class is in the image of $d_2$.

\emph{Tails $h>c$.} Here $m\le u-2$ by Lemma~\ref{num:shortRange}. At fixed $h$, apply Lemma~\ref{line} in increasing order of $l$. This accounts for every component by $d_1$ alone.

\emph{Exceptional tail.} If $h=c$ and $2c>d+3$, project the part with $m\ge b_c$ to $L'_c$. Lemma~\ref{last} gives a term-one preimage, which lifts by Lemma~\ref{sections}(a). Subtract its differential. The remainder is in the kernel of the projection, so part (c) of the same lemma applies.

\emph{Ordinary tails.} Suppose $h\le c$ and $2h\le d+3$. Project the part with $m\ge b_h$ to $L'_h$ and proceed in increasing filtration degree $j$.
On \eqref{gr} split both the quotient onto the $H^1$ cokernel and the map from $H^2$ cycles onto it equivariantly, using Lemma~\ref{marked}. Lift the resulting term-two source horizontally by Lemma~\ref{sections}(b). Its projected differential is a cycle in the next filtration step. The construction at the end of Section~\ref{lift} cancels that differential using deeper lifts at the same tail.

Complete the source to a global cycle by Step~1 as in Step~2. The comparison in Step~2 gives the prescribed cokernel class on this quotient.
The filtration splits locally as complexes, so the graded cokernels are the cokernels of the graded pieces. To remove a plane $d_1$ image, split onto the image on each piece and lift its preimage in turn. This also removes the ambiguity in choosing a representative of $d_2$. After all filtration steps, Lemma~\ref{sections}(c) accounts for the remaining kernel modulo larger tails.

\emph{Components with $m<b_h$.} In either case $m<b_h\le d=u-1$ implies $m\le u-2$. At fixed $h$ we have $l+m=r-h$, so smaller $l$ means larger $m$. Starting with the part $m\ge b_h$ just treated, apply Lemma~\ref{line} in increasing order of $l$. This completes the induction and proves \eqref{second}.

This proves Theorem~\ref{thm:main}. For $d=6$ the group $H^2(C_1)$ vanishes, and for $d=7$ it has only the empty tail. The exceptional tail first occurs at $d=12$.

\paragraph{Formal verification.}
Lean~4 checks the twenty integer lemmas of Appendix~\ref{arithmetic} (files in \texttt{lean/}).
The geometric argument, including Theorem~\ref{thm:main} and Lemmas~\ref{line}--\ref{last}, has a written proof only.
The script \texttt{checks/bounds.py} tests the arithmetic through degree~100 (see the README).

\begin{appendices}
\section{The line calculation}\label{lines}

We record two facts about Pieri maps used throughout.
In exterior Cauchy the one-letter wedge map has nonzero projection at every addable box. The sign pairing on conjugate Specht modules is perfect and restricts to pair each removable corner with its transpose, by multiplicity one.
In a branching space, exchanging adjacent letters in two valid orders has diagonal entries $\pm1/a$ in Young's orthogonal form, with $a$ the content difference, $|a|>1$. The off-diagonal entries are therefore nonzero.
In particular a symmetric or alternating Pieri line has nonzero coordinate on every valid path. A nonzero coordinate propagates under adjacent exchanges, which connect all linear extensions.

\paragraph{A truncated resolution.}
For a subspace $P\subset B$ of codimension $d$ and $\lambda$ of length $\ell>d$ with $\lambda_\ell=1$, write $\lambda^-$ for deletion of the last row.
There is an exact sequence
\begin{equation}\label{efw}
 \cdots\longrightarrow S^{c_2}P\otimes\Sch_{\gamma_2} B
 \longrightarrow P\otimes\Sch_{\lambda^-}B
 \longrightarrow\Sch_\lambda B\longrightarrow0,
 \qquad c_i=i-1+\lambda_{\ell-i+1},
\end{equation}
with term $S^{c_i}P\otimes\Sch_{\gamma_i}B$ in position $i$.
Use Eisenbud, Fl{\o}ystad and Weyman \cite[Theorem 3.2]{EFW} over $\Sym B^*$ with initial degree zero and increments $\lambda_j-\lambda_{j+1}+1$ for $j<\ell$, then ones up to $\dim B$.
Start with rows $\lambda_2-1,\dots,\lambda_\ell-1$ padded by zeros and add each increment in its own row. Steps $\ell-1,\ell$ have shapes $\lambda^-,\lambda$.
The resolved module vanishes in degrees at least $\lambda_1$ by part two of that theorem.
Restrict to $\Sym P^*$ and take degree $L=\lambda_1+\ell-1$.
Tor vanishes there by the Koszul complex on the $d$ defining linear forms since $L-d\ge\lambda_1$. Dualizing gives \eqref{efw} with $\gamma_i$ the shape at step $\ell-i$. The linear steps use the indicated Pieri maps. This works for subbundles by local splitting.

\begin{proof}[Proof of Lemma~\ref{line}]
Write $\mu=(l,\sigma)$ with $\sigma=(m,\nu)$ and $\alpha=(l-1,\sigma)$.
Use the exterior component $\alpha$ in $C_1$ and combined shapes $(l,\eta)$ for every single addition $\eta$ to $\sigma$.
The other outputs have first row $l-1$ and no smaller tail.
For the desired output the arrow is, up to nonzero scalars,
\[
 T_\alpha B\otimes D\otimes\Sch_{l-1,u,\eta}V
 \longrightarrow T_\mu B\otimes\Sch_{l-1,u,\sigma}V
\]
by splitting off a $V$ letter in the last factor, multiplying into $D$, then projecting by Pieri.
Indeed the two added boxes are in distinct columns with both orders valid. The alternating component survives by the exchange calculation above. The inclusion of the chosen shape into $Q\otimes\Sch_\mu Q$ followed by $Q\to V$ stays injective on $H^1$ since $H^0(\Sch_\mu Q(t+1))=0$. Bott and multiplicity one identify the arrow.

On the Grassmannian of two-dimensional quotients $U$ with kernel $K$ put
\[
 R=\Sch_{l-1,u}U\otimes\Sch_\sigma K,\qquad P=\ker(B\to S^{d-1}U).
\]
Bott identifies the preceding images together with the image on sections of
$T_\alpha B\otimes D\otimes K\otimes R\to T_\mu B\otimes R$,
since $K\otimes R$ gives exactly the stated additions and embeds in $V\otimes R$.
Apply \eqref{efw} with $\lambda=\mu'$ and resolve $P$ by the Koszul terms $S_{d-2-j}\otimes\ext^{j+1}K$.
Resolve $S^{c_i}P$ by the symmetric summand of the tensor resolution.
Successive long exact sequences reduce surjectivity to the following implication
\[
 a=i-1+j>0 \quad\Longrightarrow\quad H^a(R\otimes K^{\otimes(c_i+j)})=0 .
\]
Here $i=1$ includes the lift through $D\otimes K$.

Set $c=0$ in the shorter range. Put $S_0=|\sigma|\le u+c-1$ and $t_i=\lambda_{l-i+1}-1\le S_0$.
A lower shape $\theta$ has size $S_0+a+1+t_i$.
For $a=1,2$, $l-i+1\ge u-1>m$, so $t_i=0$ and $\theta_1\le m+a+1\le u+1$ by Lemma~\ref{num:lineLow}. A crossing needs at least $u+2$.
For $a=3,4$ we have $t_i\le2$ since $l-i+1\ge u-3$ and $S_0<3(u-3)$. Then $|\theta|\le u+c+a+2<2(u+2)$.
Here $S_0\le2u-6$. For $a=5,6$ and $u\le7$ use $|\theta|\le2S_0+a+1\le4u-5<3(u+2)$. For $u\ge8$ we have $l-i+1\ge u-5$ and $4(u-5)>S_0$, hence $t_i\le3$ and $S_0+a+4<3(u+2)$.
For $a\ge7$ use $2S_0+a+1<\lceil a/2\rceil(u+2)$ by checking seven and eight and adding two. These estimates are collected in Lemma~\ref{num:line}.
Each crossing row can give at most two inversions. These bounds exclude degree $a$.
\end{proof}

\paragraph{Proof of Joha's reduction \eqref{joha}.}
Put $s_j=pd+e-jd$. Model position $j$ by polynomials on $j+1$ columns of height $k$, with degree $d$ in each ordinary column, degree $s_j$ in a distinguished column and sign symmetry in the ordinary columns. The Koszul differential merges each ordinary column in turn with the distinguished one, with alternating signs. By Cauchy decomposition, restriction to rank less than $k$ kills precisely the length-$k$ part. Thus this part is the ideal of maximal minors in the indicated component.

Resolve the ideal by Eagon--Northcott \cite{EN} before taking multidegrees and sign components, which are exact operations. For the label space $F$ of dimension $j+1$ and $\dim V=k$ the free term at position $i$ has coefficient
\[
 \ext^{k+i}F\otimes\det V\otimes S^i V
\]
over $\Sym(V\otimes F)$. Mergers act naturally on the resolution and satisfy the face identities, giving a double complex of total degree $i+j$. Impossible multidegrees and oversized exterior powers give zero.

Call the labels in the exterior factor marked. At fixed $i$ take the subcomplex with the distinguished column marked, then the quotient with it unmarked. A marked ordinary column merges to zero in both, either by repetition or by passage to the quotient. The marked ordinary columns have remaining degree $d-1$ and are symmetric because of the exterior sign. Place them first before sign projection. The unmarked ordinary columns then give the usual Koszul differential up to nonzero normalization, since each merger multiplies the corresponding slot into the residual coefficient. Suppress the fixed symmetric and $V$ factors. At $j=p-i$ there are $k+i-1$ or $k+i$ marked ordinary labels and residual degree $s_j-1$ or $s_j$. This gives exactly the two groups in \eqref{joha}. If they all vanish, the subcomplex sequence gives zero row homology along the whole diagonal and hence zero total homology there.

\section{The marked presentation}\label{paths}

For $j$ marks take the multilinear part in $j$ auxiliary basis vectors of $J$ in $\ext(A\otimes(Y\oplus J))$. Annihilation by every $J\to Y$ is precisely the labeled kernel test, with the exterior sign on relabeling.
By the highest vector argument of Section~\ref{lift}, the coefficient at exterior type $(a,b)$ is the sum of $T_{(a,b,\nu)}A$ for $|\nu|=j$ with multiplicities the multilinear parts of $\Sch_\nu J$.
Inserting a $Y$ letter preserves the kernel. Its one-box maps leave the lower multiplicity unchanged and are nonzero. Indeed the highest wedge uses coefficient letters $1,\ldots,\lambda_i$ with basis vector $i$ of $Y\oplus J$ in row $i$ of $\lambda$. The next letter fills an addable box. Equivariance for $J$ then gives the assertion on multilinear parts.

\paragraph{Deleting layers.}
For fixed $j\le b<d$ and lower shape $\nu$ put $a_i=s-b-i$. Apart from the label multiplicity the layer has terms
\[
 S^iZ\otimes T_{(a_i,b,\nu)}A\otimes S^{a_i-b}Y\otimes(\det Y)^b.
\]
Here $a_0>d$ and $a_0-b\ge4$ by Lemma~\ref{num:markedParams}. On the relative projective line of sublines $x\subset Y$, write $L=Y/x$. Replace $S^{a_i-b}Y$ by $L^{a_i-b}$ and use $\det Y=x\otimes L$.
The first five terms become those of \eqref{efw} for $x D_U\subset A$ of codimension $d$, times $L^{a_0-b}(\det Y)^b$. Indeed the first four deletions remove singleton rows of the transpose. The relation projected onto $L$ multiplies $x$ into $D_U$, giving the required nonzero first-row arrows. The five terms have nonnegative fibre degrees. If $b\le d-2$ then $a_0-b\ge6$ (Lemma~\ref{num:markedParams}) and the same calculation uses seven terms and gives exactness through position four. In pushing forward through position two, the obstruction to each lift is a first higher direct image of a quotient of the term two positions back. It vanishes by relative dimension one. This proves the asserted exactness.

\paragraph{Cubes and fourth powers.}
Add a mark to $m$ previous marks of lower shape $\nu$, retaining the old label multiplicity. For output $(a,b)$ with $b\ge m+1$ the coefficient source is
$T_{(a-1,b-1,\nu)}A\otimes S^3 A$.
Pieri adds a vertical strip of three before transposition. The target consists exactly of strips adding to both upper rows and one lower row, by branching on the new label.

Each requested projection survives. First use separate coefficient letters. Each upper insertion is nonzero by the highest wedge calculation. For the last, free mark the desired final shape has a unique parent with the specified old lower type and final upper type. The new kernel occupies this whole copy by the multilinear description.
Alternating the two $Y$ letters selects symmetric coefficients because exchanging pairs changes the wedge sign. The alternating line has nonzero coordinate on every valid path, with independent coefficient paths. Finally the symmetric three-letter line projects nontrivially to this two-letter path followed by the lower addition by Appendix~\ref{lines}. This proves surjectivity.

For $b\ge m+2$ every kernel strip misses an upper row. Remove a corner in a missed row of $(a-1,b-1,\nu)$. This is possible since $b-1>m$ and if $a=b$ and row one was missed then so was row two. From this smaller shape the four additions form a vertical strip. The symmetric four-letter line has nonzero coordinate on a path starting at that corner, and the insertion there is nonzero. Hence the fourth-power relation hits that summand.
Induct on the marks. The inner relations apply at $b-1\ge m+1$, and the outer relations lift by inner surjectivity since after removing the corner the old second row is still at least $m$. Inserted pairs commute with exterior multiplication. This yields exactly \eqref{pres}.

\section{A plane interpolation argument}\label{points}

Write $\rho(m)=(m+1)(m+2)/2$ for the dimension of the plane forms of degree $m\ge0$. We prove \eqref{wedge} for $1\le j\le d-4$, $k\ge1$, $k+3j\le3d-2$, $a=d-j$.
We use Green's elementary weight-zero argument \cite[Theorem 3.a.1]{GreenI}. A section of an exterior power of an evaluation kernel with coefficient line bundle $L$ vanishes if the exterior degree is at least $h^0(L)$. Contract at that many general points. The resulting section of $L$ vanishes there, and general points impose independent conditions until the sections run out. Point evaluations span the dual, proving the assertion.

For $v=1,2$ and $k\ge v$ we have
\begin{equation}\label{dual}
 H^2(Y^{\otimes v}\otimes F_{k-v}(a))=0.
\end{equation}
By duality, $\det M=\OO(-d)$ up to constants, and $Y^*=Y(1)$ up to constants, it suffices to exclude sections of $F_{\dim S^dU-1-k+v}(j-3+v)$, since $Y$ embeds in a trivial bundle. The exterior degree is at least $\rho(d-3)+3j+1+v$, exceeding the dimension of the coefficient forms by Lemma~\ref{num:planeDuality}.

For $j=1$ take $b$ defining a smooth curve $\Sigma$ of degree $d-1$.
The image of \eqref{wedge} contains multiplication by $b$ on $H^1(F_k)$. Indeed the connecting map from $H^0(F_{k-1}(d))$ onto this group is surjective. Map the sequence of $Y$ tensored by $F_{k-1}(d-1)$ to the exterior evaluation sequence for $F_k(d-1)$ by wedging after multiplication $U\xrightarrow{b} S^dU$ in the middle. The right arrow multiplies by $b$, proving the assertion by naturality.
On $\Sigma$, $M$ splits as the kernel bundle $M_L$ for $L=\OO_\Sigma(d)$ plus three trivial summands since restriction has kernel $bU$ and is onto.
By adjunction and duality, $H^1(\Sigma,F_k|_\Sigma(d-1))$ vanishes if
$H^0(\Sigma,(\ext^{\rho_L-i} M_L)(d-3))=0$ for the occurring $i\le k$, where $\rho_L=\dim S^dU-4$. This follows from $\rho_L-k-\rho(d-3)=3d-4-k\ge1$ (Lemma~\ref{num:planeInterp}). Hence multiplication is onto.

For $j\ge2$ we construct a subbundle $Y^{\oplus j}\to M$ by $(y_i)\mapsto\sum b_i y_i$ whose quotient $N$ satisfies $H^1((\ext^k N)(a))=0$. This suffices by openness and semicontinuity. Indeed the exterior presentation has relation term $S^2(Y^{\oplus j})\otimes F_{k-2}$, omitted for $k=1$. Its twist has zero $H^2$ by \eqref{dual}, as does its image, so the presentation gives \eqref{wedge}.

Take the signed maximal minors of a general $j$ by $j-1$ matrix with $j-2$ linear columns and one column of degree $d-j+1$. The linear columns have full rank everywhere since failure costs three conditions at a point. They give
\[
 0\to\OO^{j-2}\to\OO(1)^j\to E\to0.
\]
The last column gives a general section of $E(a)$ by surjectivity on sections. Its zeros $\Gamma$ are reduced by global generation and generic smoothness. Taking determinants and Lemma~\ref{num:planeInterp} give
\[
 0\to\OO(-a)\to E\to I_\Gamma(d)\to0,\qquad
 |\Gamma|=c_2(E(a))=\rho(d-3)+j-2+\rho(a) .
\]
Thus the $b_i U$ span $H^0(I_\Gamma(d))$ of dimension $2j+2$. Their relations are the constant combinations of the linear columns. No nonzero combination vanishes at a point, proving the subbundle condition. Also $H^0(I_\Gamma(a))=0$ since $H^0(E(-j))=0$.

Every $\rho(a)$ points of $\Gamma$ impose independent conditions in degree $a$.
Indeed fix the first $j-1$ rows generally. Their determinant cuts out a smooth irreducible curve of degree $d-1$. Corank two costs four conditions and the corank-one incidence is smooth by surjectivity of evaluation, so generic smoothness applies.
On the curve the column kernel is a line bundle. Restriction of the variable last row to that line cuts out $\Gamma$. This system embeds the curve. Wherever one kernel component is nonzero the corresponding entries give all Veronese coordinates of a positive degree up to common scale, separating points and tangents, and they vanish where that component is zero.
The uniform position principle for a general hyperplane section in characteristic zero \cite[Uniform Position Lemma, \S1]{Harris} now applies. Equivalently full symmetric monodromy makes the generic ranks equal on all subsets of a given size. The full evaluation is injective, giving the claimed ranks.

Let $W_0=S^d U/H^0(I_\Gamma(d))$, $w=\dim W_0$, and $W_i$ its hyperplane vanishing at point $i$. Choose a lift of $W_0$. Then $N=\ker(E\oplus W_0\otimes\OO\to\OO(d))$, since quotienting the other constant summand by the $j$ copies of $Y$ gives $E$. We have
\[
 0\to\ext^{k-1}W_0\otimes\OO(-a)\to\ext^k N\to
 \ext^k W_0\otimes\OO\to
 \bigoplus_{i\in\Gamma}(\ext^k W_0/\ext^k W_i)_i\to0 .
\]
At each point the projection has an identity block and a row of two local parameters. Exterior powers give the displayed skyscraper cokernel and a free kernel, so the kernel identification off the points extends across them.

Twist by $a$. The left term becomes trivial. By complementary exterior powers, an obstruction dual to surjectivity on sections at the right is a tensor
\[
 z\in\ext^{w-k} W_0\otimes H_0,\quad
 H_0=(\operatorname{ev}_\Gamma S^a U)^\perp\subset(\C^\Gamma)^*,
 \qquad z(i)\in\ext^{w-k}W_i .
\]
The complementary minors show that any $\dim H_0$ coordinates determine an element of $H_0$.
Since $\dim H_0<\rho(d-3)+j\le w-k<|\Gamma|$ (the first two inequalities by Lemma~\ref{num:planeInterp}, and $|\Gamma|-w=\rho(a)-3a=\binom{a-1}{2}\ge3$ since $a=d-j\ge4$ and $k\ge1$), contracting at $w-k$ distinct points gives an element of $H_0$ vanishing there, hence zero. The evaluations span $W_0^*$, so $z=0$. This proves the required vanishing.

\section{Sections before separating the marks}\label{secproof}

\paragraph{Resolving the terms.}
Use the slot complex of Section~\ref{lift}, with $\epsilon$ the exterior degree in $K$.
To resolve the exterior part of \eqref{planes} before taking primitives, quotient out $f=2$ and take the graded sign power on $s-i+h$ slots. For $J=B\otimes K$ also restrict $f=0$ to the subcomplex consisting of $B\otimes K$ alone. These operations respect replacements. Resolve the $i$ copies of $D_U$ by their usual Koszul resolutions with symmetric projection and trivial replacements. In position $k$ of the resulting resolution there are $k$ more letters of $Y\oplus K$ than in position zero.

\paragraph{Cochains and crossings.}
To impose primitivity, take cochains for the abelian Lie algebra $\Hom(K,Y)$, tensoring in degree $q$ with $\ext^q(Y^*\otimes K)$ and pairing the derivations with their dual letters. Use the usual total complex sign. Take the prescribed \emph{joint} $Y$ type, including the cochain factor.
By Kostant's theorem \cite[Theorem 5.14]{Kostant}, in the form of \cite[\S4.5]{GHMN}, for a Schur module on $Y\oplus K$ one subtracts positions from its partition, shuffles into two internally decreasing lists with $q$ inversions and adds positions back.
If $v$ lower entries cross the second upper entry and $w$ cross the first, then
\[
 0\le w\le v\le\operatorname{rank}K\le c,\qquad q=v+w .
\]
For second upper output part $b'$ the original part in position $2+v$ was $b'+v$. The $v$ crossing entries had at least this size and together gain $q$. If $q>0$, in particular the first lower output part is at least $b'+2$.

We also use Bott on $G$ with upper factor $\Sch_\rho U$, $\rho_3\ge \tau$. In positive degree $p$, if $z$ lower rows cross, then $z\le p\le3z$ and the sum of their parts is at least $z(\tau+2)$. For just one row, its part is at least $\tau+p+1$. These follow by comparing shifted positions across the block boundary. The cochain exterior power contributes at most $2z$ to the sum of the first $z$ parts, by exterior Cauchy and the highest weight inequality.

\begin{proof}[Proof of Lemma~\ref{sections}]
Fix exterior type $(a,b)$, $a+b=s-i$, $b\ge b_h$. Suppress the determinant from $Z$ in the multiplicity calculation. Tensor throughout with $W$ from \eqref{weights}, whose third part is at least $b_h$. Combine the resolution and cochains above with derived sections on $G$, with total homological degree $k-q-p$. All filtrations are bounded.

First take resolution homology locally. Split $J$ into its inert kernel and $A\otimes K$. The replacement calculation reduces to exterior powers of $A\otimes(Y\oplus K)$. Positive cochain cohomology would have first lower part at least $b+2$, impossible since the total lower degree including cochains is $h$. Thus the complex computes the primitive bundle in degree zero. The comparison on cycles is induced by the actual coefficient projections.

Now fix $k$. Here the cochain calculation splits for the two blocks with constant coefficient factors, so cohomology is a direct summand for estimates on $G$. Set $\xi=k-q$ (the variable $t$ in the integer estimates). Before the cochain factor there are $h+\xi$ lower letters, since the slots must supply $q$ extra upper letters. For $\xi-p\le1$ and $p>0$, the first $z$ lower parts sum to at most $h+\xi+2z$, contradicting the Bott bounds with $\tau=b_h$ by Lemma~\ref{num:bott}.

For $p=0$, $\xi\le1$, exclude $q>0$ as follows. Filter at fixed $k$ by at least a given number of $Y$ letters in positive resolution positions. On the graded pieces only the degree-zero exterior slots have replacements. They give the full exterior algebra of $B\otimes(Y\oplus K)$ in the required degree. The other slots supply at most $k$ upper letters. Thus the second upper output of the Kostant calculation there is at least $b-k$, by Littlewood--Richardson after a determinant shift if necessary. The $v$ crossing entries had parts at least $b-k+v=b-\xi-w$. Counting lower letters after their gain of $q$ gives
\[
                 v(b-\xi-w)\le h+\xi .
\]
This is impossible for $b\ge d$ by Lemma~\ref{num:kostant}. At the exceptional tail the $f=0$ slot is frozen. Each slot of positive resolution degree contributes at least that degree in lower letters, including in resolutions of $D_U$. Hence the right side improves to $h+\xi-k=h-q$, impossible also for $b=d-1$ by the same lemma.

Through total degree one only $p=q=0$ remains. In degree zero the only input is the ordinary resolution differential on primitive sections from $k=1$, and there is no output. Negative degrees vanish. This proves acyclicity and the asserted surjection since degree-zero primitive sections are exactly the horizontal sections by exterior Cauchy and \eqref{weights}.

For $i=0$, $J=B\otimes K$, the sole positive slot at $k=1$ is $D\otimes Y\otimes K$, inert under replacements in this quotient. Its image wedges a $D K$ coefficient in an upper position. At target shape $\mu=(l,m,\nu)$ take each upper removal $\alpha$ and each allowed lower addition to $\mu$ for the combined source. As in Appendix~\ref{lines} their arrows together have images on sections given by
\begin{equation}\label{insert}
 T_\alpha B\otimes D\otimes K\otimes W\otimes\Sch_\nu K
 \longrightarrow T_\mu B\otimes W\otimes\Sch_\nu K .
\end{equation}
Indeed the two boxes are separated since $c+1<d-1$, and the upper wedge is the nonzero Pieri map by Appendix~\ref{paths}. In passing to sections $K\otimes\Sch_\nu K$ gives exactly the lower additions within the rank. Other outputs have larger tails. This proves the kernel assertion.

\paragraph{Separating the marks.}
Suppose $2h\le d+3$. In either plane cohomology row every piece of \eqref{gr} has a polynomial $U$ factor of third part at least $d+2$, apart from inert coefficients and remaining $K$ factors. For $H^2$ this follows from \eqref{weights}. For $H^1$ we have $d+i\le m=b+i\le d+1$. The binary subspace of $A\otimes Y$ for any chosen two coordinates of $U$ has dimension $2d$. Thus the exterior part contributes at least $s-i-2d\ge2-i$ occurrences of the third coordinate, in addition to $m$ from $W$, giving at least $d+2$ by Lemma~\ref{num:separating}. This weight bound survives subquotients.

In the filtration by marks we must now lift sections from each quotient to its filtration step. To see why this is possible, resolve only the inert factors $P\otimes K$ or $P'$. Both start at lower degree two and add one per resolution step. For $P$ use Koszul, and for $P'$ the terms at step $k$ are $\Sch_{(2,1^k)}K\otimes S_{d-2-k}$. Indeed in each Koszul strand for the square of the positive-degree ideal of $\Sym K$ delete coefficient degrees zero and one. Homology can occur only at the new end, the hook image from $\ext^{k+1}K\otimes K$. Choose equivariant minimal generators by reductivity and extend to $\Sym V$ by local flatness. Tensor products and alternating summands preserve the counts.

For higher cohomology $p>0$ test degree $p+k$ at step $k$. The lower size is at most $2h+k\le d+3+k$. One crossing needs at least $d+2+p+k+1$, excluded by Lemma~\ref{num:separating}, and several are excluded by Lemma~\ref{num:manyCrossings}. Consequently all the pieces have vanishing higher cohomology. Starting with the deepest step, the exact sequences
\[
 0\to\mathcal F^{j+1}D^a_i(L)\to\mathcal F^jD^a_i(L)
 \to\operatorname{gr}^j D^a_i(L)\to0
\]
give vanishing of higher cohomology for the steps themselves and surjectivity on sections onto each quotient. Composing with the lift of the whole term proves the lemma.
\end{proof}

\section{Removing a kernel letter}\label{normproof}

\begin{proof}[Proof of Lemma~\ref{normal}]
Fix upper type $(l,m)$ with $m\ge d+3$ and put $g=r+1-l-m$, so $0\le g\le c-3$. Use the full slot complex of Section~\ref{lift} on $r$ slots, including $f=2$, with graded sign projection, cochains, joint upper type $(l,m)$, $W$ from the second row of \eqref{weights} and derived sections. Write $i$ for slot degree. On primitive sections the differential is precisely $\partial$, since only removal of a $K$ letter can reach the next lower tail from the least degree. Taking the slot homology class of a primitive cycle gives a primitive class by equivariance. In position one this is the stated plane term by the calculation of $I_d,X,Z$.

At fixed $i$ the lower degree before cochains is $g+i-q-1$. In total degrees $i-q-p\le2$ only $p=0$ matters by Lemma~\ref{num:bott} with $t=i-q-1$. For $p=0$ the full slot terms are Schur sums on $Y\oplus K$ with constant coefficients. Positive cochain cohomology would force first lower part at least $m+2$, whereas the bound including cochains is $g+1+2<m+2$ by Lemma~\ref{num:margins}. Hence inclusion of the primitive section complex identifies its first homology with total homology in degree one.

Filter by at least $e$ slots with $f=2$. The slot differential preserves the count and replacements cannot decrease it. On each graded complex take slot homology first as sheaves. This leaves only position $i=e$. Thus $e=0$ has no positive total homology. For $e=1$ the edge map in degree one injects into ordinary sections of slot homology, since cochain and section degrees only subtract. On cycles this map is projection to the actual slot class.

For $e\ge2$ compute in the other order. At fixed $i$ the same Bott estimate excludes $p>0$ in total degree one. Thus $q=i-1>0$. Filter further by the upper count in positive-degree slots as in Appendix~\ref{secproof}. The designated slots supply $(\det Y)^e$, the other positive slots at most $i-e$ upper letters. The second upper output in the degree-zero exterior algebra is at least $m-i$. Counting crossing parts as before gives $v(m-1-w)\le g$, contradicting Lemma~\ref{num:kostant}. Every such piece has zero degree-one homology.

Finally a primitive cycle in position one has only $e=0,1$ components. Work on an affine \v Cech cover with nonnegative section degrees. Kill its $e=0$ part by subtracting a lift of a total boundary in that graded complex. In the $e=1$ part the ordinary slot class at $q=p=0$ is unchanged, since only a replacement can raise $e$ and it raises $q$ as well. If that class was zero, the edge injection kills the next piece, and the higher pieces vanish as just proved. This proves injectivity. For a horizontal cycle the slot class is precisely obtained by coefficient projection and multiplication on the marks.
\end{proof}

\section{The exceptional tail}\label{lastproof}

\begin{proof}[Proof of Lemma~\ref{last}]
Here $h=c$, $s=2d+2$. Write $j$ for the number of \emph{active} marks and put
\[
 T_j=T(j,s;d-1),\qquad E_j^a=\HH^a(T_j(d))
\]
before label alternation. In exterior type $(a',b)$ we have $a'+b=s-i$ with $a'\ge b\ge d-1$. Thus $i\le4$ and $a'+i\ge d+1$ by Lemma~\ref{num:exceptionalTail}, excluding plane $H^0$ by Bott.

Every third part in $E_j^a$ is at least $d+2$. This is clear for the plane $H^2$ terms by \eqref{weights}. For plane $H^1$, at most $d+b$ binary coefficient letters occur in the exterior part. Indeed the two columns of $(a',b)'$ take distinct letters within each column, and the binary subspace of $A$ has dimension $d$. Thus the distinguished third coordinate occurs at least $s-i-d-b$ times there. Adding $b+i$ from plane cohomology gives the bound by Lemma~\ref{num:exceptionalTail}.

\paragraph{The two smallest numbers of active marks.}
We claim
\begin{equation}\label{two}
 E_0^{-1}=0,\qquad E_0^0=H^0(F_s(d)),\qquad
 E_1^0\subseteq E_0^0\otimes A .
\end{equation}
For $j=0,1$ pass first to the complexes without a cutoff. Each discarded layer has $b\le d-2$, so the deletion argument in Appendix~\ref{paths} gives exactness through position four. For one mark the layer $b=0$ is absent by the description there. The discarded quotient has zero hypercohomology in degrees $-2,-1,0$ by plane dimension. Thus the full complexes have the same groups in degrees $-1,0$. For zero marks the full resolution gives the first two assertions.

For one mark the full complex is the kernel of
\[
 C(s)\otimes A\longrightarrow C(s+1)\otimes Y^* ,
\]
wedging on the right with the marked letter paired with the variable in $Y$. Its cokernel in position $i$ is
\[
 S^i Z\otimes\ext^{s+1-i} A\otimes S^{s+2-i}Y\otimes(\det Y)^{-1}.
\]
Indeed by exterior Cauchy and the one-box calculation each removable $Y$ corner is hit. Only the rational weight with second part $-1$ remains. This cokernel complex is exact. On the relative line of subspaces $x\subset Y$ with $L=Y/x$ it is the direct image of the complex with terms
\[
 S^i(D_U\otimes x)\otimes\ext^{s+1-i}A\otimes L^{s+1}\otimes x^* .
\]
Projection to $L$ again gives the insertion of $x D_U$ in $A$. This resolves, up to the common line, the $(s+1)$st exterior power of a quotient of rank $d$, hence zero. The terms have nonnegative fibre degrees, so the direct image complex is exact as well. The image of the wedge map therefore resolves $F_{s+1}\otimes Y^*$. Its twisted hypercohomology in degree $-1$ vanishes, giving the injection in \eqref{two}.

\paragraph{The improved weight bound.}
In fact every third part in $E_0^0$ and $E_1^0$ is at least $d+4$. For the first space take a Koszul cycle in $\ext^s S^d U\otimes S^d U$ and write $U=U_2\oplus\langle z\rangle$ with $\dim U_2=2$. Work at fixed $z$ weight in a monomial basis. If at most $d$ wedge factors are binary, at least $d+2$ use $z$, and at most $d$ can use it exactly once. This gives weight at least $d+4$ by Lemma~\ref{num:thirdPart}.

In smaller weight every wedge must therefore contain all $d+1$ binary monomials. Project the cycle equation to the output with exactly $d$ binary factors. Only binary removals contribute. Fixing the other factors and the omitted monomial recovers the residual coefficient times that monomial, so injectivity of multiplication forces the coefficient to vanish. This proves the bound, which passes to $E_1^0$ by \eqref{two}.

\paragraph{The flag calculation.}
On $G$ the relative plane hypercohomology of $L'_c(d)$ in degree $a$ has pieces
\[
 \ext^{c-j}(P\otimes K)\otimes
       (E_j^a\otimes K^{\otimes j})_{\alt}
\]
by local splitting of \eqref{gr} as complexes. Test degree $p$ on $G$ with $a=1-p$. For $p=0$ use Lemma~\ref{marked}. For $p\ge1$ resolve the inert factors as in Appendix~\ref{secproof}. At step $k$ the lower size is $2c-j+k$ and the cohomological degree is $p+k$. Two or more crossing rows are impossible by Lemma~\ref{num:manyCrossings}. A single crossing requires at least $\tau+p+k+1$ for third-part bound $\tau$. If $p=1$ and $j\le1$, take $\tau=d+4$. For $j\ge2$, or $j\ge1$ and $p\ge2$, or $p\ge3$, take $\tau=d+2$. Lemma~\ref{num:lastTail} excludes the crossing in all these cases. The remaining $j=0,p=2$ term vanishes by \eqref{two}. Thus total hypercohomology in degree one on the flag variety vanishes.

Compute instead term by term. By Appendix~\ref{secproof} the plane cohomology terms are acyclic over $G$ in positions zero through two. Hence in these positions we obtain sections of the plane rows with their actual differentials. The same acyclicity holds at $i=3,4$ by the identical whole-term calculation, which uses only $b,\rho_3\ge d-1$ and the frozen marks. The only further possible input to the cokernel is from plane $H^2$ in position two, excluded by $s+2<2(d+3)$ (Lemma~\ref{num:exceptionalTail}). Position four can have plane $H^2$, but a differential from there to position zero would require cohomological degree four. Thus the cokernel on the plane $H^1$ sections at position zero survives to the limit and must vanish.
\end{proof}

\section{Integer estimates}\label{arithmetic}

All variables in this appendix range over the integers. The letters are local to each lemma. The following guide groups the estimates by their use.
\begin{center}
\begin{tabular}{ll}
Lemmas & Application\\
\hline
\ref{num:endpoint}, \ref{num:diagonal}, \ref{num:filtration}--\ref{num:lengthReduction} & Range and diagonal reductions (Sections 1--2)\\
\ref{num:line}, \ref{num:lineLow} & Line calculation (Appendix A)\\
\ref{num:markedParams}--\ref{num:planeInterp} & Plane relations (Section 3 and Appendices B--C)\\
\ref{num:concavity}, \ref{num:bott}--\ref{num:margins} & Crossings (Appendices D--E)\\
\ref{num:manyCrossings}, \ref{num:separating} & Lifting sections (Appendices D and F)\\
\ref{num:lastTail}, \ref{num:thirdPart}, \ref{num:exceptionalTail} & Exceptional tail (Appendix F)
\end{tabular}
\end{center}

\begin{lemma}\label{num:endpoint}
Suppose $6\le d$. Then $2d+1+\min\{d-4,\lfloor(d+5)/2\rfloor\}$ equals $\min\{3d-3,\lfloor(5d+7)/2\rfloor\}$, and this minimum equals $3d-3$ exactly when $d\le13$.
\end{lemma}
\begin{proof}Add the integer outside the minimum to both arguments. Compare $6d-6$ with $5d+7$.\end{proof}

\begin{lemma}\label{num:concavity}
Suppose $1\le v\le d-4$. Then $d-3\le v(d-2-v)$ and $d-2\le v(d-1-v)$.
\end{lemma}
\begin{proof}The first difference is $(v-1)(d-3-v)$. Add $v\ge1$.\end{proof}

\begin{lemma}\label{num:diagonal}
Suppose $6\le u$, $r\le3u-5$ and $2\le i$. Then $r+i<(i+1)(u+i+1)$.
\end{lemma}
\begin{proof}At $i=2$ this follows by substitution. Each increment increases the right side by more than one.\end{proof}

\begin{lemma}\label{num:line}
Suppose $6\le u$ and $s\le2u-6$. Then $s<3(u-3)$ and
\begin{align*}
 a\le4 &\implies s+a+3<2(u+2),\\
 a\le6,\ u\le7 &\implies 2s+a+1<3(u+2),\\
 a\le6,\ u\ge8 &\implies s<4(u-5)\ \text{and}\ s+a+4<3(u+2),\\
 a\ge7 &\implies 2s+a+1<\lfloor(a+1)/2\rfloor(u+2).
\end{align*}
\end{lemma}
\begin{proof}Substitute $s=2u-6$ throughout. Use the largest allowed $a$ in the first three lines. In the last use $2\lfloor(a+1)/2\rfloor\ge a$ and $\lfloor(a+1)/2\rfloor\ge4$.\end{proof}

\begin{lemma}\label{num:bott}
Suppose $6\le d$, $d-1\le b$, $g\le d-4$, $t\le p+1$, $1\le z$ and $p\le3z$. If $z=1$, then $g+t+2<b+p+1$. If $2\le z$, then $g+t+2z<z(b+2)$.
\end{lemma}
\begin{proof}The first follows by substitution. For the second the difference is at least $z(d-4)-(d-3)>0$.\end{proof}

\begin{lemma}\label{num:kostant}
Suppose $1\le v\le d-4$, $w\le v$, $t\le1$ and $g\le d-4$. If $d\le b$, then $g+t<v(b-t-w)$. If $d-1\le b$, then $g<v(b-t-w)$.
\end{lemma}
\begin{proof}Use $b-t-w\ge b-1-v$ and Lemma~\ref{num:concavity}.\end{proof}

\begin{lemma}\label{num:margins}
Suppose $c\le d-4$, $g\le c-3$ and $d+3\le m$. Then $c+1<d-1$ and $g+3<m+2$.
\end{lemma}
\begin{proof}Both $c+1$ and $g+3$ are at most $d-3$.\end{proof}

\begin{lemma}\label{num:manyCrossings}
Suppose $6\le d$, $2\le z$, $1\le p$ and $p+k\le3z$. Then $d+5+k<z(d+4)$.
\end{lemma}
\begin{proof}Use $k\le3z-1$ and $z(d+1)>d+4$.\end{proof}

\begin{lemma}\label{num:lastTail}
Suppose $2c\le d+5$, $0\le j$ and $1\le p$. If $p=1$, then $2c-j<d+4+p+1$. If $j\ge2$, or both $j\ge1$ and $p\ge2$, or $p\ge3$, then $2c-j<d+2+p+1$.
\end{lemma}
\begin{proof}Substitute $2c\le d+5$ and use $j+p\ge3$ in the second assertion.\end{proof}

\begin{lemma}\label{num:thirdPart}
Suppose $x\le d$ and $y\le d$. Then $d+4\le y+2(2d+2-x-y)$.
\end{lemma}
\begin{proof}The difference is $2(d-x)+(d-y)$.\end{proof}

\begin{lemma}\label{num:filtration}
Suppose $2c\le d+5$ and $g\le c$. If $g<c$, then $2g\le d+3$. If $2g>d+3$, then $g=c$ and $2g\le d+5$.
\end{lemma}
\begin{proof}A strict drop decreases twice the integer by at least two.\end{proof}

\begin{lemma}\label{num:tailCutoff}
Suppose $c\le d-4$ and $i\le2$. Then $2d+2+c+i-2(d+3)\le c-2$ and $c+1<d-1$.
\end{lemma}
\begin{proof}Cancel $2d$ and substitute the two upper bounds.\end{proof}

\begin{lemma}\label{num:shortRange}
Suppose $6\le u$, $u+1\le l$ and $c\le u-5$. If $r\le2u-1$ and $l+m\le r$, then $m\le u-2$ and $r\le3u-5$. If $r=2u+c$, $l+m+g=r$ and $c+1\le g$, then $m\le u-2$ and $r\le3u-5$.
\end{lemma}
\begin{proof}Since $u\ge6$ we have $2u-1\le3u-5$. Substitute the lower bounds on $l$ and $g$ into the sums.\end{proof}

\begin{lemma}\label{num:lengthReduction}
Suppose $6\le d$, $c\le d-4$, $c+4\le k$, $0\le i$ and $p=2d+1+c$. Then $p-k-2i+1\le2d-2$, $d-1\le d+di-1$, $p-k-2i+1\le2(d+di-1)$, $p-k-2i\le2d-2$, $d-1\le d+di$ and $p-k-2i\le2(d+di)$.
\end{lemma}
\begin{proof}Substitute $k\ge c+4$ and use $di\ge0$ from $d\ge6$ and $i\ge0$.\end{proof}

\begin{lemma}\label{num:lineLow}
Suppose $u+1\le l$, $m\le u-2$, $a\le2$ and $i\le a+1$. Then $u-1\le l-i+1$, $m<l-i+1$ and $m+a+1<u+2$.
\end{lemma}
\begin{proof}Since $i\le3$ we have $l-i+1\ge u-1>m$, and $m+a+1\le u+1<u+2$.\end{proof}

\begin{lemma}\label{num:markedParams}
Suppose $6\le d$, $c\le d-4$, $0\le j\le g\le c$, $b\le d-1$ and $s=2d+2+c-g$. Then $s\le3d-2$, $1\le s-2j$, $(s-2j)+3j\le3d-2$, $d<s-b$, $4\le s-2b$, and if $b\le d-2$ then $6\le s-2b$.
\end{lemma}
\begin{proof}From $0\le j\le g\le c\le d-4$ we get $2d+2\le s\le3d-2$, $s-2j\ge2d+2-2c\ge10$ and $s+j\le2d+2+c\le3d-2$. Substitute $s\ge2d+2$ and the upper bound on $b$.\end{proof}

\begin{lemma}\label{num:planeDuality}
Suppose $6\le d$, $1\le j\le d-4$, $k+3j\le3d-2$ and $1\le v\le2$. Then $(d-2)(d-1)/2+3j+1+v\le(d+1)(d+2)/2-1-k+v$ and $(j-2+v)(j-1+v)/2<(d-2)(d-1)/2+3j+1+v$.
\end{lemma}
\begin{proof}The difference $(d+1)(d+2)/2-(d-2)(d-1)/2$ equals $3d$, and $k\le3d-2-3j$ gives the first inequality. For the second, $(d-2)(d-1)-(j-2+v)(j-1+v)=(d-j-v)(d+j+v-3)\ge0$ and $3j+1+v>0$.\end{proof}

\begin{lemma}\label{num:planeInterp}
Suppose $6\le d$, $1\le j\le d-4$, $k+3j\le3d-2$ and $a=d-j$. If $j=1$, then $(d+1)(d+2)/2-4-k-(d-2)(d-1)/2=3d-4-k$ and $1\le3d-4-k$. If $2\le j$, then $j(j-1)/2+ja+a^2=(d-2)(d-1)/2+j-2+(a+1)(a+2)/2$, $(d-2)(d-1)/2+j\le(d+1)(d+2)/2-2j-2-k$ and $(d-2)(d-1)/2+j-2<(d-2)(d-1)/2+j$.
\end{lemma}
\begin{proof}Use $(d+1)(d+2)/2-(d-2)(d-1)/2=3d$ and $k\le3d-2-3j$. For the point count multiply by two and substitute $a=d-j$.\end{proof}

\begin{lemma}\label{num:separating}
Suppose $2g\le d+3$, $g\le c$, $d\le b$, $1\le p$ and $s=2d+2+c-g$. Then $2-i\le s-i-2d$, $d+2\le(b+i)+(s-i-2d)$ and $2g+k<d+2+p+k+1$.
\end{lemma}
\begin{proof}Substitute $s=2d+2+c-g$ with $c-g\ge0$ and $b\ge d$, and use $2g\le d+3$ with $p\ge1$.\end{proof}

\begin{lemma}\label{num:exceptionalTail}
Suppose $0\le i$, $d-1\le b\le a'$, $s=2d+2$ and $a'+b=s-i$. Then $i\le4$, $d+1\le a'+i$, $(s-i-d-b)+(b+i)=d+2$, $s+2<2(d+3)$ and $s+4=2(d+3)$.
\end{lemma}
\begin{proof}From $2(d-1)\le a'+b=2d+2-i$ we get $i\le4$, and $2(a'+i)\ge a'+b+2i=2d+2+i\ge2d+2$ gives $a'+i\ge d+1$. The remaining assertions follow from $s=2d+2$.\end{proof}

\end{appendices}

\raggedright

\end{document}